\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={No polynomial bound for the phylogenetic complexity of cyclic groups},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\title{No polynomial bound for the\\phylogenetic complexity of cyclic groups}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 3, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24784365}\\
\small \href{https://github.com/6/clank-lab/tree/cyclic-tripod-degrees-v1/results/cyclic-tripod-degrees/checks}{Computer checks}\\
\small \href{https://github.com/6/clank-lab/tree/cyclic-tripod-degrees-v1/results/cyclic-tripod-degrees/lean}{Lean development}}

\begin{document}
\maketitle
\begin{abstract}
We study the toric ideals of group-based phylogenetic models on a three-leaf star. For the cyclic group of order 17, Pochuev found a degree-18 binomial required up to scalar in every binomial generating set, disproving the group-order bound of Sturmfels and Sullivant. His example extends to more leaves and to equations defining the whole variety. We disprove Micha{\l}ek's polynomial-bound conjecture with an infinite family. For $k\geq2$, put $r=3^{k-1}$ and $N=3r(2r+1)$. Over every field, the cyclic group of order $N$ has such a required binomial of degree $6(2^r-1)$, exponential in $\sqrt{N}$. Exactly two tables of our triples of labels have the prescribed counts at each leaf. Their multiplicities double along two sequences of powers of two. We use Pochuev's two-table argument and his specialization setting the other variables to zero. His construction of a boundary point gives the global set-theoretic bound over algebraically closed fields, and appending zero columns gives the bound for every number of leaves at least three. Lean checks the two-table assertion on indexed cells. The cyclic labeling and the ideal argument have hand proofs.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

In a group-based model of evolution, the states form a finite abelian
group $G$. Edge transition probabilities depend on the difference of
the endpoint states, as in the binary symmetric and Kimura three-parameter
models. In Fourier coordinates the parametrization is monomial, and its
invariants form a toric ideal. Sturmfels and Sullivant generate a tree's
ideal from those of its vertex stars and from edge quadrics
\cite[arXiv version, Theorem~24]{ss}. We consider the three-leaf star,
or \emph{tripod}.

Write $C_m=\Z/m\Z$. Fix a field $K$. A \emph{flow} on the $n$-leaf
star $K_{1,n}$ is a tuple $g\in G^n$ with $\sum_j g_j=0$. The
group-based toric ideal $I(G,n)$ is the kernel of
\[
 K[X_g:g\text{ a flow}]\longrightarrow K[y_{j,a}:1\leq j\leq n,\ a\in G],
 \qquad X_g\longmapsto\prod_{j=1}^n y_{j,g_j}.
\]
A degree-$d$ monomial is an unordered table of $d$ flows. Its image
records its \emph{margins}, the multiset
of labels in each column. Tables with given margins form a \emph{fiber}
\cite[Section~2]{mv}. A binomial is \emph{indispensable} if every
binomial generating set contains a nonzero scalar multiple of it.

Let $\phi(G,n)$ be the least degree bound for generators of $I(G,n)$.
The \emph{phylogenetic complexity} is $\phi(G)=\sup_{n\geq3}\phi(G,n)$.
Our bounds hold over every $K$. Micha{\l}ek's Conjecture~8.4 of August 6,
2012 reads “There exists a polynomial $P$ such that
$\phi(G,K_{1,3})\leq P(G)$.” Conjecture~9.4 of June 4, 2013 reads
“There exists a polynomial $Q$ such that $\phi(G,K_{1,3})\leq Q(|G|)$.”
\cite[v2, p.~20 and v3, p.~23]{mich}

\begin{theorem}\label{thm:main}
For each integer $k\geq2$, let $r=3^{k-1}$, $N=3r(2r+1)$ and
$D=6(2^r-1)$. For every field $K$ and $n\geq3$, the ideal
$I(C_N,n)$ has an indispensable binomial of degree $D$, and every
polynomial generating set has an element of degree at least $D$.
Over every algebraically closed field the same degree is necessary to
define the whole affine variety set-theoretically, or its projectivization by
homogeneous equations.
\end{theorem}

\begin{corollary}\label{cor:disproof}
For the orders of Theorem~\ref{thm:main}, $\phi(C_N,3)\geq D$ and
$\displaystyle\lim_{k\to\infty}(\log_2 D)/\sqrt N=1/\sqrt6$.
Hence no polynomial in $|G|$ bounds $\phi(G,3)$, disproving
Micha{\l}ek's conjecture.
\end{corollary}
\begin{proof}
The inequality is Theorem~\ref{thm:main}. For the limit, use
$N=6r^2+3r$ and $\log_2 D=r+O(1)$.
\end{proof}

Micha{\l}ek uses the generating degree in v2, Definition~3.3, and the
largest degree of a minimal homogeneous generating set in v3,
Definition~4.3 \cite{mich}. The theorem bounds both from below.
For each fixed $G$, Micha{\l}ek and Ventura proved $\phi(G)<\infty$
\cite[Theorem~3.12]{mv}, and Draisma and Eggermont bounded the
set-theoretic degree over $\mathbb C$ uniformly in the tree
\cite[Theorem~1.1]{de}. As $|G|$ varies, a gap remains between our
tripod lower bound exponential in $\sqrt{|G|}$ and the exponential
upper bound in $|G|$ that Micha{\l}ek derives from Sturmfels's
degree bound \cite[v3, p.~23]{mich}, \cite[Theorem~4.7]{stu}.

Sturmfels and Sullivant conjectured $\phi(G)\leq |G|$
\cite[Conjecture~29 in print, Conjecture~27 in the arXiv version]{ss}.
Micha{\l}ek and Ventura also singled out $\phi(G,3)\leq |G|$
\cite[Conjecture~4.2]{mv}. Pochuev disproved both with two disjoint
18-row tables over $C_{17}$. In his Theorem~1, “Every move changing
either table has size 18.” The theorem concludes
“$\phi(\Z/17\Z,n)\geq18\ \text{for every }n\geq3,\quad
\phi(\Z/17\Z)>17$” \cite{pochuev}. We use his two-table obstruction
(Lemma~2), specialization (Proposition~4), boundary point (Corollary~5)
and extension by zero columns (proof of Theorem~1).

We construct such pairs for infinitely many groups by splitting $C_N$
as $C_{3^k}\times C_{2r+1}$ via the Chinese remainder theorem.
The second factor gives each of $2r+1$ blocks a distinct tag, preventing
entries from different blocks from pairing in the first two columns.
In the first factor, 2 generates the units modulo $3^k$. The third
column links blocks along two doubling sequences starting at $1$ and
$-1$. Its counts force the weights $2^{r-1},\ldots,1$ on each
sequence up to a common factor, leaving exactly two tables.
Section~\ref{sec:verification} gives the Lean counterpart.

\section{Two tables with the same margins}\label{sec:support}

Put $p=3^k=3r$ and $h=2r+1$. Since $p$ is a power of $3$ and
$h\equiv1\pmod 3$, we have $\gcd(p,h)=1$ and
$C_N\simeq C_p\times C_h$. The residue 2 has order $2r$ modulo $p$,
so $2^r=-1$ and the units are precisely $\pm2^j$ for $0\leq j<r$
(Appendix~\ref{app:units}).

Index the blocks by $S=\{0\}\cup C_p^\times$ and assign them distinct
tags $\tau_i\in C_h$ with $\tau_0=0$. In block $i$ the allowed first
labels are $(a,\tau_i)$ and the allowed second labels are $(b,-\tau_i)$.
The allowed third labels are $(-s,0)$ for $s\in S$. In each matrix
below $a$ indexes the rows and $b$ the columns, in the order listed.
\[
\begin{array}{c|c|c|c}
 \text{block}&\text{row values}&\text{column values}&s=a+b\\ \hline
 i\in C_p^\times &a\in\{0,i\}&b\in\{0,i\}&
    \begin{pmatrix}0&i\\ i&2i\end{pmatrix}\\[4pt]
 0 &a\in\{-1,0\}&b\in\{0,1\}&
    \begin{pmatrix}-1&0\\0&1\end{pmatrix}
\end{array}
\]
The four \emph{cells} of block $i$ are the flows
$((a,\tau_i),(b,-\tau_i),(-a-b,0))$ with $a,b$ as listed. We call
$a+b$ the \emph{symbol} of the cell. Let $E$ consist of all flows with
allowed labels in each column. Pairing a first label from block $i$ with
a second label from block $i'$ requires $\tau_i-\tau_{i'}=0$ and hence
$i=i'$. Conversely, every displayed cell has its symbol in $S$.
Thus $E$ consists of exactly $4h$ distinct flows.

The two \emph{chains} of unit blocks are $1,2,\ldots,2^{r-1}$ and
$-1,-2,\ldots,-2^{r-1}$, in their doubling order modulo $p$.
Assign each block a positive integer weight
\begin{equation}\label{eq:weights}
 x_0=2^r-1,\qquad x_{2^j}=x_{-2^j}=2^{r-1-j}
 \quad(0\leq j<r).
\end{equation}
Form $T_+$ by taking $x_i$ copies of each diagonal cell of block $i$,
and $T_-$ by taking $x_i$ copies of each off-diagonal cell. The first
and second margins coincide, assigning $x_i$ to each label of that
block. For example, when $p=9$ the unit chains are $(1,2,4)$ and
$(-1,-2,-4)$. Their weights are $(4,2,1)$, and block 0 has weight 7.
The resulting tables each have $2(7+7+7)=42$ rows for $C_{63}$.

\section{The third margin and its integer kernel}\label{sec:kernel}

For $i\in S$ a change by one from both off-diagonal cells to both
diagonal cells preserves the first two margins. In the free abelian
group on third symbols, with basis $e_s$ for $s\in S$, it changes the
third margin by
\[
 z_i=e_0+e_{2i}-2e_i\quad(i\ne0),\qquad
 z_0=e_{-1}+e_1-2e_0 .
\]
The two occurrences of symbol $i$ in a unit block give the coefficient
$-2$ that produces the powers of two in \eqref{eq:weights}.

For his two tables with multiplicity vectors $\alpha,\beta$ and margin
matrix $M$, Pochuev obtained “$\ker_{\Q}M=\Q(\beta-\alpha)$”
\cite[Lemma~3]{pochuev}. We compute the corresponding line for every
$k$ and use an entry of weight one to determine its integer points.

\begin{lemma}\label{lem:line}
The integer solutions of $\sum_{i\in S}t_i z_i=0$ are exactly
$t=\ell x$ with $\ell\in\Z$.
\end{lemma}
\begin{proof}
First solve over $\Q$. At each unit $s$ the equation is
\[
 2t_s=t_{s/2}+\mathbf{1}_{\{1,-1\}}(s)t_0 .
\]
Putting $a=t_1$, $b=t_{-1}$ and $c=t_0$, the equations along the
interiors of the two chains give
$t_{2^j}=2^{-j}a$ and $t_{-2^j}=2^{-j}b$ for $0\leq j<r$.
Since $2^r=-1$, the predecessors of $1$ and $-1$ lie at the ends of
the opposite chains. Their equations read
\[
 2a=2^{1-r}b+c,\qquad 2b=2^{1-r}a+c .
\]
Subtracting gives $a=b$, and either equation gives
$c=(2-2^{1-r})a$. The remaining equation at zero follows because
every $z_i$ has coordinate sum zero. Taking $a=2^{r-1}$ gives $x$.
Since its last chain entry is 1, every integer vector on the line
$\Q x$ is an integer multiple of $x$.
\end{proof}

\begin{lemma}\label{lem:fiber}
The full fiber of $T_-$ consists of $T_-$ and $T_+$. The two tables
share no flow and each has $D$ rows.
\end{lemma}
\begin{proof}
Any table with the margins of $T_-$ uses only allowed labels and hence
lies on $E$. In block $i$ the first two margins force the entries to be
\[
 \begin{pmatrix}t_i&x_i-t_i\\ x_i-t_i&t_i\end{pmatrix},
 \qquad 0\leq t_i\leq x_i .
\]
Relative to $T_-$ its third-margin difference is $\sum_i t_i z_i$.
Lemma~\ref{lem:line} forces $t=\ell x$ and the inequalities allow
exactly $\ell=0,1$. Both choices satisfy all margins. Their cells are
disjoint. The sum of the weights along either unit chain is $2^r-1$,
also the weight of block zero. Each table therefore has
$2\sum_i x_i=6(2^r-1)$ rows.
\end{proof}

\section{Degree and set-theoretic equations}\label{sec:ideal}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Pochuev's Lemma~2 states that if fixed column multisets admit just two
$m$-row tables of flows with no common row, “they cannot be connected
by moves of size less than $m$” \cite{pochuev}. For $n=3$ we apply
this obstruction to $T_+$ and $T_-$ in the polynomial ring.
Let $M_+,M_-$ be their monomials and put $F=M_+-M_-$. Grade the ring
by all its margins. Distinct image monomials are linearly independent.
Thus a binomial $\alpha u-\beta v$ with distinct monomials $u,v$ and
nonzero coefficients lies in $I(C_N,3)$ only if the margins agree and
$\alpha=\beta$. The ideal contains no monomial.
Express $F$ using any binomial generating set, expand the polynomial
coefficients into monomials, and retain the component of the common
multidegree of $M_\pm$. At least one nonzero monomial multiple of a
generator occurs in this component. By Lemma~\ref{lem:fiber} its two
distinct terms must be $M_+$ and $M_-$ up to coefficients. The multiplying
monomial divides both, so is 1. The generator is thus a scalar multiple
of $F$.

For arbitrary generators we use Pochuev's specialization. With $R_E$
the polynomial ring on his chosen flows and $F$ his degree-18 binomial,
Proposition~4 states “$\pi(I)=I\cap R_E=(F)$” \cite{pochuev}.
For our flows, let $\pi$ set all
variables outside $E$ to zero. Monomials with equal margins either both
survive or both vanish. If one uses a label outside the allowed sets,
so does the other, and $E$ contains every flow with allowed labels.
Grouping terms with the same image under the defining monomial map
shows that the ideal is spanned over $K$ by differences of monomials
with equal margins. Hence $\pi(I(C_N,3))$ is the ideal of relations on
$E$. For any such difference the signed counts in block $i$ have the
form $(t_i,-t_i,-t_i,t_i)$ in the order upper left, upper right,
lower left, lower right, since the first and second margin differences vanish. The zero third margin imposes the equations of
Lemma~\ref{lem:line} with no bounds on $t_i$. After canceling a common
monomial and exchanging the terms if necessary, the difference is
$M_+^\ell-M_-^\ell$ for some positive integer $\ell$. This is divisible
by $F$. Since $\pi(F)=F$, we obtain
\[
                    \pi(I(C_N,3))=(F).
\]
Specialization cannot raise degree. Thus every element of the ideal of
degree below $D$ specializes to zero, so such polynomials cannot
generate the ideal.

For the set-theoretic conclusion, Pochuev's Corollary~5 states
“$F\notin\sqrt{J_{\leq17}}$”, where $J_{\leq17}$ is generated by the ideal
elements of degree at most 17 in his example \cite{pochuev}. Take the
point with coordinate 1 on every diagonal cell of our blocks and 0
elsewhere. Every ideal element of degree below $D$ vanishes there,
whereas $F$ evaluates to 1. Over an algebraically closed field the
kernel of the monomial map is prime, hence the vanishing ideal of its
variety. Equations of smaller degree therefore cannot define the whole
affine variety. The point is nonzero, so it also rules out homogeneous
equations of smaller degree defining the projective variety.

The point lies on the coordinate boundary. Over $\mathbb C$,
Casanellas, Fern\'andez-S\'anchez and Micha{\l}ek construct equations
of degree at most $|G|$ on a Zariski-open set where the flow
coordinates are nonzero \cite[arXiv version, Theorem~3.15 for the tripod]{cfsm}.
Our obstruction concerns equations valid on the whole variety, including
that boundary.

For $n>3$ append $n-3$ zero columns as in Pochuev's proof of
Theorem~1 \cite{pochuev}. The new margins force every appended entry
to be zero. Thus the allowed flows are precisely $E$ with zeros
appended, the fiber still has two tables, and projection gives the same
ideal $(F)$ after relabeling. The boundary point applies as before.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

The Lean counterpart of Lemma~\ref{lem:fiber} is
\texttt{CyclicTripod.Table.tableFiber\_iff}. For every $r\geq1$, a
nonnegative integer assignment to the $4(2r+1)$ cells has the margins
of $T_-$ if and only if it equals $T_-$ or $T_+$. The theorem
\texttt{endpoints\_ne} distinguishes them. Lean uses formal symbols for
zero and the positions on the two chains, with doubling and the sign
change at the ends. Their identification with residues modulo $3^k$,
the Chinese remainder labeling of the flows (Section~\ref{sec:support})
and the ideal and variety arguments (Section~\ref{sec:ideal}) are hand proofs.

An independent calculation from the cyclic residues recovers the allowed
flows and verifies the two-table fibers at $k=2$ ($N=63$, $D=42$) and
$k=3$ ($N=513$, $D=3066$). Run \texttt{python3 checks/verify.py} from
the result directory for these examples, and \texttt{lake build} in
\texttt{lean/} for the indexed theorem.

\begin{appendices}
\section{The order of 2 modulo powers of 3}\label{app:units}

For every $a\geq0$, the exact power of 3 dividing $4^{3^a}-1$ is
$3^{a+1}$. At $a=0$ this is $4-1=3$. For the induction, put
$u=4^{3^a}$. Since $u\equiv1\pmod3$, the factor $u^2+u+1$ is
congruent to 3 modulo 9. The identity
$u^3-1=(u-1)(u^2+u+1)$ then gives the next exponent.
Thus the order of 4 modulo $3^k$ divides $3^{k-1}$ and does not divide
$3^{k-2}$, so it equals $r$. The order of 2 is either $r$ or $2r$.
It must be even since $2\equiv-1\pmod3$, and $r$ is odd. Hence 2
has order $2r$, the number of units. Its $r$th power is $-1$, since
in $(u-1)(u+1)\equiv0\pmod{3^k}$ at most one factor can be divisible
by 3.
\end{appendices}

\end{document}